\documentclass[11pt]{article}
\usepackage[a4paper,margin=30mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Linear stability at the upper P\'olya bound for convex domains},
            pdfauthor={Yiheng Fang}}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\cH}{\mathcal H}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Per}{\operatorname{Per}}
\newcommand{\interior}{\operatorname{int}}
\newcommand{\proj}{\operatorname{proj}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\supp}{\operatorname{supp}}
\allowdisplaybreaks[1]
\title{Linear stability at the upper P\'olya bound\\for convex domains}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $\lambda_1$ and $T$ denote the first Dirichlet eigenvalue and the
torsional rigidity of a bounded convex domain of volume $V$, perimeter
$P$ and inradius $R$. In every dimension $n\ge2$ we prove
\[
 c_n\left(\frac{PR}{V}-1\right)
 \le \frac{\pi^2}{12}-\frac{\lambda_1 T}{V}
 \le \frac{\pi^2}{6}\left(\frac{PR}{V}-1\right)
\]
with $c_n>0$. Thus a sequence maximizes the P\'olya functional precisely
when $PR/V\to1$. To obtain a uniform gap away from this regime, we
compute the limit of the functional under expansion in several
directions at arbitrary rates. The limit combines the infimum of
the eigenvalues of the transverse sections with the integral of their
torsional rigidities. Finally, tapered strips and their products show
that the exponent $4/3$ in the upper bound for
$\lambda_1R^2-\pi^2/4$ in terms of $PR/V-1$ is optimal.
\end{abstract}

\section{Introduction}

Let $\Omega\subset\R^n$ be nonempty, bounded, open and convex, with
$n\ge2$. Write $\lambda=\lambda_1(\Omega)$ for the first Dirichlet
eigenvalue of $-\Delta$ and $T=T(\Omega)$ for the torsional rigidity,
normalized by
\[
 T=\int_\Omega u\dd x,\qquad
 -\Delta u=1\ \text{in }\Omega,\qquad u\in H^1_0(\Omega).
\]
The equation is understood weakly. We denote by $V=|\Omega|$ the volume,
by $P=\cH^{n-1}(\partial\Omega)$ the perimeter and by
$R=\max_{\overline\Omega}\dist(x,\partial\Omega)$ the inradius.
The P\'olya functional and the geometric quantity we use to measure its
deficit are
\[
 F(\Omega)=\frac{\lambda T}{V},\qquad
 \beta(\Omega)=\frac{PR}{V}-1.
\]
Both quantities are invariant under dilations. On an interval of
half-length $R$ one has $\lambda R^2=\pi^2/4$ and $T/(R^2V)=1/3$.
In higher dimensions the product of these two interval values is the
sharp upper bound for $F$~\cite{Colbrook,ZZ}. For the boxes
$(-L,L)^{n-1}\times(-1,1)$ with $L\ge1$, the two largest faces
alone contribute $V/R$ to the perimeter. The remaining faces give
$\beta=(n-1)/L$. For a general convex domain the same excess has an
interpretation in terms of the inner parallel sets. If $P_s$ denotes
the perimeter at depth $s$, coarea gives
\[
 \beta=\frac{1}{V}\int_0^R(P-P_s)\dd s.
\]
We show that this integrated loss of perimeter measures, to first
order and uniformly over all convex domains, the loss in the product
of the two interval values.

\begin{theorem}\label{thm:main}
For every $n\ge2$ there is a constant $c_n>0$ such that every nonempty
bounded open convex set $\Omega\subset\R^n$ satisfies
\begin{equation}\label{eq:main}
 c_n\beta(\Omega)
 \le \frac{\pi^2}{12}-\frac{\lambda_1(\Omega)T(\Omega)}{|\Omega|}
 \le \frac{\pi^2}{6}\,\beta(\Omega).
\end{equation}
The power one is optimal on both sides.
\end{theorem}

The proof gives an explicit lower bound for small $\beta$. The
constant $c_n$ for the full class is obtained by compactness.

\begin{corollary}\label{cor:seq}
In each fixed dimension $n\ge2$ the supremum of $F$ is $\pi^2/12$
and is unattained. A sequence $(\Omega_j)$ in this class is maximizing
if and only if
\[
 \frac{P(\Omega_j)R(\Omega_j)}{|\Omega_j|}\longrightarrow 1.
\]
\end{corollary}

We also determine the optimal order of the eigenvalue correction.
Throughout the paper put $a=\pi^2/4$.

\begin{theorem}\label{thm:eigen}
There is a finite constant $H_n$ such that, under the hypotheses of
Theorem~\ref{thm:main},
\begin{equation}\label{eq:eigen}
 0\le\lambda R^2-a\le H_n\beta^{4/3}.
\end{equation}
In each dimension there are convex domains $\Omega_L$ with
$\beta(\Omega_L)\to0$ for which
\[
 \lambda_1(\Omega_L)R(\Omega_L)^2-a\ge c'_n\beta(\Omega_L)^{4/3}
\]
for all sufficiently large $L$, with $c'_n>0$.
\end{theorem}

\subsection{Prior estimates and the local comparison}

Van den Berg, Buttazzo and Pratelli~\cite[Conjecture~4.2]{vdBBP}
proposed the sharp endpoint values of $F$ on convex domains.
Colbrook~\cite{Colbrook} established the sharp upper constant in all
dimensions. Zhang and Zhou~\cite[Theorem~1.1]{ZZ} proved the strict
inequality $F(\Omega)<\pi^2/12$ for bounded convex domains.
At the lower endpoint, Amato, Della Pietra, Gavitone and
Sannipoli~\cite[Theorem~1.2]{ADGS} obtained quantitative stability.

To separate the contributions of the two factors, write
\[
 \tau=\frac{T}{R^2V},\qquad A=\frac13-\tau,\qquad D=\frac a3-F.
\]
Then
\begin{equation}\label{eq:identity}
 D=aA-(\lambda R^2-a)\tau .
\end{equation}
Amato, Gavitone and Sannipoli~\cite[Theorem~1.4 and Corollary~1.6
of the preprint]{AGS}
proved a two-sided comparison of $A$ with $\beta$ and the estimate
$0\le\lambda R^2-a\le a(n+1)\beta$. In \eqref{eq:identity} these bounds
allow cancellation at first order.

The upper bound in \eqref{eq:eigen} follows from the reverse
Hersch--Protter inequality of
Saracco~\cite[Proposition~5.1, equations (5.1)--(5.3)]{Saracco}.
Indeed, let
\[
 h=h(\Omega)=\inf_{E\subseteq\Omega}\frac{\Per(E)}{|E|},
\]
where $E$ has positive volume and finite perimeter in $\R^n$. We have
$1\le Rh\le PR/V$, as recalled in Lemma~\ref{lem:normal} below.
For $p=2$ Saracco's estimate gives
\begin{equation}\label{eq:saracco}
 X=\frac{2R\sqrt{\lambda}}{\pi},\qquad
 0\le X-1\le m_{n,2}(Rh-1)^{4/3}.
\end{equation}
A cube of half-side $R/\sqrt n$ in an inball gives $\lambda R^2\le an^2$
by separation of variables. Thus $X\le n$ and
\[
 \lambda R^2-a=a(X+1)(X-1)\le a(n+1)m_{n,2}\beta^{4/3}.
\]
Together with the torsion comparison this already implies
Theorem~\ref{thm:main} for small $\beta$. The examples in
Section~\ref{sec:taper} also show that the exponent in
\eqref{eq:saracco} cannot be increased.

\subsection{From local to global stability}

The main issue is to rule out maximizing sequences along which
$\beta$ stays bounded away from zero. Strictness on each bounded
domain alone gives no uniform gap, since fixing the inradius leaves
the diameter unrestricted. We normalize the inradius to one and use an
inscribed ellipsoid to separate the directions of bounded extent from
those in which the domains expand. After passing to a subsequence,
rescaling the expanding directions gives a full-dimensional limit $G$.
When at least one direction expands, let $U$ be the projection of $G$
onto the expanding directions and $G_x$ its transverse section at
$x\in U$. The limiting value of the functional is
\begin{equation}\label{eq:profile}
 \frac{1}{|G|}\left(\inf_{x\in U}\lambda_1(G_x)\right)
                 \int_U T(G_x)\dd x .
\end{equation}
For the Rayleigh quotient it suffices to localize a test near one
section. For torsion we construct tests that are nearly optimal on
all sections above a compact subset of $U$. In transverse dimension
at least two, integrating the strict inequality on each section gives
a limit strictly below $a/3$, even if the section deficits have
infimum zero. For interval sections, equality requires constant length.
In this case the eigenvalue converges to $a$ and the torsion estimate
forces $\beta\to0$.

Section~\ref{sec:gap} proves the global estimate using this argument.
Sections~\ref{sec:distance} and~\ref{sec:disk} give direct proofs of the
local estimates, including a construction of a large disk of centers
of almost maximal balls. Section~\ref{sec:taper} proves sharpness of
the eigenvalue correction. For completeness, the appendix gives the
strict inequality on bounded sections by the level-set method of
Zhang and Zhou.

\section{The uniform gap and the proof of linear stability}\label{sec:gap}

\subsection{Variational and geometric preliminaries}

For a nonempty bounded open set $G\subset\R^d$ we use
\begin{equation}\label{eq:var}
 \lambda_1(G)=\inf_{v\ne0}\frac{\int_G|\nabla v|^2}{\int_G v^2},
 \qquad
 T(G)=\sup_v\int_G(2v-|\nabla v|^2).
\end{equation}
Both extrema are taken over $H^1_0(G)$. By density one can restrict
the tests to $C_c^\infty(G)$. Indeed, if $u$ is the torsion function,
the expression in the supremum equals $T(G)-\int_G|\nabla(v-u)|^2$.
Thus inclusion decreases $\lambda_1$ and increases $T$. Under dilation
by a factor $b>0$ the quantities $\lambda_1,T,V,P,R$ scale respectively
by $b^{-2},b^{d+2},b^d,b^{d-1},b$.

Let $B$ denote the closed unit ball in the ambient space. A convex body
is a compact convex set with nonempty interior. We write $K=\overline
\Omega$, so that $\Omega=\interior K$. The support function
$h_L(e)=\max_{x\in L}x\cdot e$ on the unit sphere determines a convex
body $L$ by separation. If $rB\subset L$ and
$\|h_{L'}-h_L\|_\infty\le\epsilon r$ with $0\le\epsilon<1$, then
$h_L\ge r$ implies
\begin{equation}\label{eq:sandwich}
 (1-\epsilon)L\subset L'\subset(1+\epsilon)L .
\end{equation}
It follows by translation, monotonicity and scaling that volumes,
inradii, eigenvalues and torsional rigidities of interiors converge
under uniform convergence of support functions to that of a convex body.

We use the following elementary ellipsoid comparison. For every convex
body $L\subset\R^n$ there is an ellipsoid $E$ with center $z$ such that
\begin{equation}\label{eq:ell}
 E\subset L\subset z+J_n(E-z),\qquad J_n=2n(n+1).
\end{equation}
To see this, choose an inscribed simplex of maximal volume, which exists
by compactness, and map it affinely onto the simplex with vertices
$0,e_1,\ldots,e_n$. Replacing one vertex by a point of the transformed
body multiplies the volume by the absolute value of the corresponding
barycentric coordinate. Hence all Cartesian coordinates of the
transformed body are in $[-1,1]$. The simplex contains the ball about
its centroid of radius $1/((n+1)\sqrt n)$ by the distances to the
facets. The whole body lies in the concentric ball of radius $2\sqrt n$.
Pulling back the two balls proves \eqref{eq:ell}.

We record the estimates needed in this section, with proofs given
later. When $R=1$, Sections~\ref{sec:distance} and~\ref{sec:disk} give
\begin{align}
 &0<\beta\le n-1,\qquad
 b_n\beta\le \frac13-\frac TV\le\frac23\beta,\qquad
 b_n=\frac{3}{256(n-1)},\label{eq:torsion}\\
 &0\le \lambda-a\le H_n\beta^{4/3}.\label{eq:local-eig}
\end{align}

\subsection{The limit under anisotropic expansion}

We use the strict upper bound in the following form.
\begin{proposition}[{\cite[Theorem~1.1]{ZZ}}]\label{prop:strict}
If $G\subset\R^k$ is nonempty, bounded, open and convex, and $k\ge2$,
then $\lambda_1(G)T(G)<a|G|/3$.
\end{proposition}
A proof is included in Appendix~\ref{app:strict}. Every interval gives
equality in dimension one.

For a thin domain with thickness function $d$, van den Berg, Buttazzo
and Pratelli~\cite[Section~5]{vdBBP} studied the limiting functional
in terms of the first and third moments of $d$. The next proposition
recovers this formula for interval sections and treats sections of
arbitrary dimension. The expansion factors may diverge at different
rates.

\begin{proposition}\label{prop:sections}
Let $G\subset\R^m\times\R^k$ be nonempty, bounded, open and convex,
with $m,k\ge1$. Write $U$ for its projection onto $\R^m$,
and set
\[
 G_x=\{y\in\R^k:(x,y)\in G\},\qquad
 \lambda_*=\inf_{x\in U}\lambda_1(G_x).
\]
Suppose that
$B_j(x,y)=(l_{j,1}x_1,\ldots,l_{j,m}x_m,y)$, where $l_{j,i}>0$ and
$l_{j,i}\to\infty$ for each $1\le i\le m$. Then
\begin{equation}\label{eq:sections}
 \lim_{j\to\infty}\lambda_1(B_jG)=\lambda_*,
 \qquad
 \lim_{j\to\infty}\frac{T(B_jG)}{\det B_j}=\int_U T(G_x)\dd x .
\end{equation}
Consequently $F(B_jG)$ converges to \eqref{eq:profile}. This limit is
at most $a/3$, with equality precisely when $k=1$ and all the intervals
$G_x$ have the same length.
\end{proposition}

\begin{proof}
All sections lie in a fixed ball, so $0<\lambda_*<\infty$ and
$T(G_x)$ is bounded. For $z\in C_c^\infty(B_jG)$ put $w=z\circ B_j$.
Each $w(x,\cdot)$ has compact support in $G_x$. Hence
\[
 \frac{1}{\det B_j}\int_{B_jG}|\nabla z|^2
 \ge\int_G|\nabla_y w|^2\ge\lambda_*\int_G w^2,
\]
which gives $\lambda_1(B_jG)\ge\lambda_*$. Conversely, fix $x\in U$
and $0\ne v\in C_c^\infty(G_x)$. Compactness of $\{x\}\times\supp v$
gives a neighborhood $N\subset U$ of $x$ with $N\times\supp v\subset G$.
Extend $v$ by zero. For $0\ne\chi\in C_c^\infty(N)$ take on $B_jG$
the test whose pullback by $B_j$ is $\chi(x)v(y)$. Its Rayleigh
quotient is
\[
 \frac{\int_{G_x}|\nabla v|^2}{\int_{G_x}v^2}
 +\sum_{i=1}^m l_{j,i}^{-2}
                 \frac{\int_N|\partial_i\chi|^2}{\int_N\chi^2}.
\]
For fixed tests the sum tends to zero, independently of the relative
rates of expansion. Taking the upper limit and then the infimum over
$v$ and $x$ proves the eigenvalue limit.

For the torsion limit, write $t(x)=T(G_x)$. We first show that $t$
is continuous on $U$. Fix a ball of radius $2r$ whose closure lies
in $U$. For distinct $x,x'$ in the concentric ball of radius $r/2$,
let $\theta=|x'-x|/r<1$ and
put $z_0=x+(x'-x)/\theta$. For any $y_0\in G_{z_0}$, convexity gives
\[
 (1-\theta)G_x+\theta y_0\subset G_{x'}.
\]
Thus $t(x')\ge(1-\theta)^{k+2}t(x)$, and interchanging $x,x'$ proves
continuity.

For $v\in C_c^\infty(G_x)$ and $w\in C_c^\infty(G)$ set
\[
 J_x(v)=\int_{G_x}(2v-|\nabla_y v|^2)\dd y,\qquad
 J(w)=\int_U J_x(w(x,\cdot))\dd x .
\]
Pulling back the variational principle gives
\begin{equation}\label{eq:pullback}
 \begin{aligned}
 \frac{T(B_jG)}{\det B_j}
 &=\sup_{w\in C_c^\infty(G)}
 \left(J(w)-\sum_{i=1}^m l_{j,i}^{-2}\int_G|\partial_{x_i}w|^2\right)\\
 &\le\int_U t(x)\dd x .
 \end{aligned}
\end{equation}
For fixed $w$ the sum tends to zero. It therefore suffices to
approximate the right-hand side by $J(w)$.

Fix $\epsilon>0$ and a compact set $C\subset U$ with
$\int_{U\setminus C}t(x)\dd x<\epsilon$. At each $x\in C$ choose a
test $v\in C_c^\infty(G_x)$ with $J_x(v)>t(x)-\epsilon$. As above,
its zero extension is admissible with the same value throughout a
neighborhood $N$ of $x$. By continuity, we may shrink $N$ so that
$J_{x'}(v)>t(x')-2\epsilon$ for $x'\in N$. Take a finite subcover
$(N_i)$ of $C$ with tests $v_i$ and smooth nonnegative functions
$\alpha_i\in C_c^\infty(N_i)$ whose sum is at most one on $U$ and
equals one on $C$. Then $w(x,y)=\sum_i\alpha_i(x)v_i(y)$ belongs to
$C_c^\infty(G)$. By concavity of $J_x$ and $J_x(0)=0$,
\[
 J_x(w(x,\cdot))\ge
 \sum_{i:\,x\in N_i}\alpha_i(x)J_x(v_i)
 \ge \mathbf{1}_C(x)t(x)-2\epsilon .
\]
Integration gives $J(w)\ge\int_U t(x)\dd x-\epsilon(1+2|U|)$.
Taking the lower limit in \eqref{eq:pullback} for this test and then
letting $\epsilon\downarrow0$ proves \eqref{eq:sections}.

Since $|B_jG|=(\det B_j)|G|$, the limit of $F(B_jG)$ is
\eqref{eq:profile}. If $k\ge2$, Proposition~\ref{prop:strict} gives
\[
 \lambda_*T(G_x)\le\lambda_1(G_x)T(G_x)<\frac a3|G_x|.
\]
The difference $a|G_x|/3-\lambda_*T(G_x)$ is measurable by Fubini's
theorem and the continuity proved above. It is positive
throughout the nonempty open set $U$, so its integral is strictly
positive. Since $\int_U|G_x|\dd x=|G|$, the limit is strictly below
$a/3$.

If $k=1$, let $d(x)=|G_x|$ and $d_*=\sup_U d$. The interval formulas
$t(x)=d(x)^3/12$ and $\lambda_1(G_x)=\pi^2/d(x)^2$ give
\[
 \lim_{j\to\infty}F(B_jG)
 =\frac a3\,\frac{\int_U d(x)^3\dd x}{d_*^2\int_U d(x)\dd x}.
\]
As $d$ is continuous and positive, equality with $a/3$ is equivalent
to $d\equiv d_*$. In that case the lower and upper endpoints of
$G_x$ differ by a constant. The former is convex and the latter
concave, so both are affine.
\end{proof}

\subsection{Compactness after rescaling}

Slicing along principal directions also occurs in Saracco's analysis of
maximizing sequences for ratios of Dirichlet eigenvalues
\cite[Theorem~4.11]{Saracco}. Here it is essential to control torsion
on the full family of sections. We pass to a fixed domain before
applying Proposition~\ref{prop:sections}.

\begin{proposition}\label{prop:gap}
For every $\eta>0$ there is a $\delta(n,\eta)>0$ such that
\[
 \beta(\Omega)\ge\eta\quad\Longrightarrow\quad D(\Omega)\ge\delta(n,\eta).
\]
\end{proposition}

\begin{proof}
If this fails, Proposition~\ref{prop:strict} and dilation invariance give
a sequence $\Omega_j$ with $R_j=1$, $\beta_j\ge\eta$ and $F_j\to a/3$,
where subscripts denote the quantities of $\Omega_j$. Translate and
rotate so that the ellipsoids in \eqref{eq:ell} for $K_j=\overline
{\Omega_j}$ are centered at the origin and have coordinate semiaxes
$l_{j,1}\ge\cdots\ge l_{j,n}$. Comparing inradii yields
$1/J_n\le l_{j,n}\le1$. Passing to a subsequence, each semiaxis
converges in $[1/J_n,\infty]$. Let $m$ be the number tending to
infinity and $k=n-m\ge1$.

Define $B_j$ as in Proposition~\ref{prop:sections}, taking
$B_j$ to be the identity if $m=0$. By \eqref{eq:ell} there are fixed
$0<r<b$ such that
\[
 rB\subset L_j:=B_j^{-1}K_j\subset bB .
\]
Indeed, the normalized ellipsoids have their first $m$ semiaxes equal
to one and the others uniformly bounded above and below. The support
functions of $L_j$ are bounded by $b$ and $b$-Lipschitz. By
Arzel\`a--Ascoli we can assume they converge uniformly to a function
$h_\infty$. The body
\[
 L=\bigcap_{|e|=1}\{z:z\cdot e\le h_\infty(e)\}
\]
lies between the same two balls and has support function $h_\infty$.
For each $e$ a subsequential limit of maximizing points in $L_j$
belongs to $L$ and attains $h_\infty(e)$.

Put $G=\interior L$ and $\epsilon_j=\|h_{L_j}-h_\infty\|_\infty/r$.
By \eqref{eq:sandwich}, for large $j$,
\[
 (1-\epsilon_j)B_jG\subset\Omega_j\subset(1+\epsilon_j)B_jG .
\]
The two inclusions bound $\lambda_j$ between
$(1+\epsilon_j)^{-2}\lambda_1(B_jG)$ and
$(1-\epsilon_j)^{-2}\lambda_1(B_jG)$. Applying monotonicity and
scaling also to torsion and volume gives
\[
 q_j^{-(n+2)}\le\frac{F_j}{F(B_jG)}\le q_j^{n+2},
 \qquad q_j=\frac{1+\epsilon_j}{1-\epsilon_j}.
\]
Since $q_j\to1$, we have $F(B_jG)\to a/3$. If $m=0$, this contradicts
Proposition~\ref{prop:strict} on $G$. For $m\ge1$,
Proposition~\ref{prop:sections} forces $k=1$ and all the sections
$G_x$ to be intervals of a common length $d_*$.

It remains to recover the length scale in the bounded direction.
The outer domain $(1+\epsilon_j)B_jG$ contains an open unit ball, so one
of its vertical sections contains an interval of length two. Thus
$(1+\epsilon_j)d_*\ge2$ and $d_*\ge2$. By \eqref{eq:sections} and
the bounds for $\lambda_j$,
\[
 a\le\lim_{j\to\infty}\lambda_j=\frac{\pi^2}{d_*^2}\le a,
\]
where the first inequality follows from \eqref{eq:local-eig}.
Now \eqref{eq:torsion} gives
\[
 \limsup_{j\to\infty}F_j\le a(1/3-b_n\eta)<a/3,
\]
the desired contradiction.
\end{proof}

The argument also identifies the possible limits of maximizing
sequences under this normalization. Indeed, the assumption
$\beta_j\ge\eta$ entered only in the last estimate. Thus for any
maximizing sequence with $R_j=1$, every subsequential limit obtained
above has $m=n-1$ and $d_*=2$. By the affine dependence of the interval
endpoints proved in Proposition~\ref{prop:sections}, its interior is
of the form
\[
 G=\{(x,y):x\in U,\ |y-\ell(x)|<1\}
\]
for an affine function $\ell$ on $U$.

\begin{proof}[Proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:seq}]
Normalize $R=1$. Combining \eqref{eq:identity}, \eqref{eq:torsion} and
\eqref{eq:local-eig}, using $0<\tau\le1/3$, gives
\begin{equation}\label{eq:local}
 ab_n\beta-\frac{H_n}{3}\beta^{4/3}\le D\le\frac{2a}{3}\beta .
\end{equation}
For $\beta\le\eta_n=(3ab_n/(2H_n))^3$, the first inequality in
\eqref{eq:local} gives $D\ge ab_n\beta/2$.
For $\beta\ge\eta_n$ use Proposition~\ref{prop:gap} and
$\beta\le n-1$. This proves \eqref{eq:main} with
\[
 c_n=\min\left\{\frac{ab_n}{2},\frac{\delta(n,\eta_n)}{n-1}\right\}.
\]
The compactness argument gives this lower constant nonconstructively.

For $L\ge1$ the box $(-L,L)^{n-1}\times(-1,1)$ has $R=1$ and
$\beta=(n-1)/L$ by summing the face areas. Thus $F\to a/3$ along
these boxes. Since $\beta>0$ for every domain under consideration,
the supremum is unattained. The equivalence in Corollary~\ref{cor:seq}
follows from \eqref{eq:main}. Along the same boxes $D/\beta^p$
tends to zero for $p<1$ and to infinity for $p>1$. This proves
optimality on both sides.
\end{proof}

\section{The distance function and the torsion deficit}\label{sec:distance}

We prove \eqref{eq:torsion} and the lower bound in
\eqref{eq:local-eig}. Throughout this section and the next we take
$R=1$. Write $d(x)=\dist(x,\partial\Omega)$ for $x\in\Omega$.

\subsection{Inner parallel bodies}

Let $\pi_e$ be orthogonal projection onto $e^\perp$ and $\sigma$ the
rotation-invariant probability measure on the unit sphere. We use
Cauchy's projection formula for the perimeter of a convex body $L$,
\begin{equation}\label{eq:cauchy}
 P(L)=q_n\int_{\mathbb S^{n-1}}|\pi_e L|_{n-1}\dd\sigma(e),
 \qquad q_n=\frac{2}{\int_{\mathbb S^{n-1}}|e\cdot e_1|\dd\sigma(e)} .
\end{equation}
Here $|\cdot|_i$ denotes $i$-dimensional volume in the relevant affine
space. Indeed, the area formula on the Lipschitz boundary with outer
unit normal $\nu$ gives
$\int_{\partial L}|\nu\cdot e|\dd S=2|\pi_e L|_{n-1}$.
Every interior point of the projection lifts to an interior point of
$L$, as one sees by extending the segment from a projected interior
point and taking a convex combination of lifts. Its fiber therefore
meets the boundary twice, and the boundary of the projection is null.
Averaging proves \eqref{eq:cauchy}, in particular the monotonicity of
perimeter under inclusion of convex bodies.

For $0\le s\le1$ put $K_s=\{x:x+sB\subset K\}$ and, for $s<1$, set
\[
 p(s)=P(K_s),\qquad f(s)=P-p(s).
\]
The inequalities $x\cdot e\le h_K(e)-s$ for all unit $e$ describe
$K_s$. For $0<s<1$ its boundary is the level set $\{d=s\}$, since
the minimum slack in these inequalities is $d(x)-s$ for $x\in K_s$.
The set $K_1$ has empty interior by maximality of the inradius, hence
zero volume by convexity. At differentiability points of $d$ one has
$|\nabla d|=1$, by the slope toward a nearest boundary point. Coarea
therefore gives, for every bounded measurable $g$,
\begin{equation}\label{eq:coarea}
 \int_\Omega g(d)\dd x=\int_0^1 g(s)p(s)\dd s,\qquad
 \int_0^1 f(s)\dd s=P-V=\beta V .
\end{equation}
By nesting and \eqref{eq:cauchy}, $f$ is nondecreasing. It is positive
for $s>0$ since $K_s+sB\subset K$ implies strict volume gain in every
projection. Dilation of $K$ about an incenter by $1-s$ gives a subset
of $K_s$ by convexity. Thus $p(s)\ge(1-s)^{n-1}P$ and
$P/n\le V<P$, proving $0<\beta\le n-1$.

\subsection{Estimates along inward normals}

\begin{lemma}\label{lem:normal}
For $R=1$ one has
\[
 \lambda\ge a,\qquad T\le\int_\Omega d^2\dd x,\qquad
 1\le h(\Omega)\le P/V.
\]
\end{lemma}

\begin{proof}
First suppose that $K$ is a polytope of inradius at most one. In its
interior $d$ is the minimum of the affine distances to the supporting
planes of the facets. The minimum is unique off finitely many tie
planes. The normal foot on the minimizing plane belongs to the facet
since $x+d(x)B\subset K$, and lies in its relative interior by
uniqueness. Conversely, from a point in the relative interior of a
facet, that facet is uniquely closest along an initial segment of the
inward normal, since all the comparisons are affine. These segments
partition the polytope up to a null set, with volume element given by
facet area times length. On a segment of length $\ell\le1$ the distance
is the normal coordinate $s\in(0,\ell)$.

A smooth compactly supported test restricts to a function $w$ with
$w(0)=0$. Even reflection at $\ell$ and the Dirichlet inequality on
$(0,2\ell)$ give
\[
 \int_0^\ell |w'|^2\dd s\ge\frac a{\ell^2}\int_0^\ell w^2\dd s.
\]
Integration by parts and completion of the square yield
\begin{align*}
 \int_0^\ell(2w-|w'|^2)\dd s
 &=\int_0^\ell\big(2(\ell-s)w'-|w'|^2\big)\dd s\\
 &\le\ell^3/3=\int_0^\ell s^2\dd s .
\end{align*}
Integrating over the facets and dropping tangential energy proves
the first two claims by \eqref{eq:var}. Moreover,
\[
 \int_0^\ell|w|\dd s\le\int_0^\ell(\ell-s)|w'|\dd s
 \le\int_0^\ell |w'|\dd s .
\]

For general $K$, convex hulls of finite nets of vanishing mesh in $K$
approximate its support function uniformly. These inscribed polytopes
have inradius at most one, and their interior distances are bounded
above by $d$. The first two bounds pass to the limit by
\eqref{eq:sandwich}. The polytopes eventually contain each compact
subset of $\Omega$ in their interiors. Consequently the last
one-dimensional inequality gives $\int_\Omega |v|\le\int_\Omega
|\nabla v|$ for every $v\in C_c^\infty(\Omega)$.

For a set $E$ admissible in the definition of $h$, contract $E$ by a
factor $0<\rho<1$ about an incenter. By convexity the contracted set
$E_\rho$ has distance at least $1-\rho$ from $\partial\Omega$.
Convolve its indicator with a smooth nonnegative kernel of mass one
supported in a ball about zero of radius less than $1-\rho$. The
resulting test has integral $\rho^n|E|$ and its gradient has
$L^1$ norm at most $\Per(E_\rho)=\rho^{n-1}\Per(E)$, by convolution
of the distributional derivative. Letting $\rho\uparrow1$ gives
$|E|\le\Per(E)$. The choice $E=\Omega$ proves the upper bound for $h$.
\end{proof}

\subsection{The two-sided torsion estimate}

We give a direct proof of the comparison in \eqref{eq:torsion}.
The test $d-d^2/2$ is Lipschitz with zero trace. By \eqref{eq:var}
and \eqref{eq:coarea},
\[
 T\ge\int_0^1(4s-2s^2-1)p(s)\dd s\ge P/3-\beta V ,
\]
since the polynomial has mean $1/3$ and maximum one on $[0,1]$.
This proves $A\le2\beta/3$.

For the other direction we first control how early the loss of
perimeter can occur. With $m=n-1$, we claim
\begin{equation}\label{eq:radial}
 f(r)\le m\frac rs f(s)\qquad(0<r<s<1).
\end{equation}
Let $\theta=r/s$. Convexity gives
$K_r\supset(1-\theta)K+\theta K_s$. In each projection of
\eqref{eq:cauchy} take an interior point of $\pi_e K_s$ as origin
and let $U\ge W$ be the radial lengths of $\pi_e K$ and $\pi_e K_s$
in a given direction. The radial length of $\pi_e K_r$ is at least
$U-\theta(U-W)$. Now
\[
 U^m-\big(U-\theta(U-W)\big)^m
 \le m\theta U^{m-1}(U-W)\le m\theta(U^m-W^m).
\]
Polar integration, over two rays for $m=1$, and then
\eqref{eq:cauchy} prove \eqref{eq:radial}.

By Lemma~\ref{lem:normal}, \eqref{eq:coarea} and symmetrization,
\begin{align*}
 VA&\ge\int_0^1(s^2-1/3)f(s)\dd s\\
 &=\int_{0<r<s<1}(s^2-r^2)\big(f(s)-f(r)\big)\dd r\dd s .
\end{align*}
The integrand is nonnegative. On the rectangle $0<r<1/(4m)$,
$1/2<s<1$, the factors are at least $3/16$ and $f(s)/2$ by
\eqref{eq:radial}. Monotonicity gives
$\int_{1/2}^1 f(s)\dd s\ge\beta V/2$. Hence
\[
 VA\ge\frac{3}{16}\,\frac{1}{4m}\,\frac12\,\frac{\beta V}{2}
 =b_n\beta V,
\]
which completes the proof of \eqref{eq:torsion}.

\section{A disk of centers and the eigenvalue estimate}\label{sec:disk}

Saracco~\cite[proof of Proposition~5.1, Steps 2--5]{Saracco}
constructs a cylinder in a Cheeger set and interpolates with a diameter
of an inball. A related cylinder construction using a projected domain
appears in van den Berg, Ferone, Nitsch and Trombetti
\cite[proof of Theorem~1.5]{vdBFNT}. Here we find the base disk in an
inner parallel body by estimating its perimeter and the perimeter loss
at a second depth.

\begin{lemma}\label{lem:disk}
If $\beta\le1/8$ and $t=1-4\beta$, then $K_t$ contains an
$(n-1)$-dimensional disk of radius at least $d_n/\beta$, where
$d_n>0$ depends only on $n$.
\end{lemma}

\begin{proof}
By monotonicity and \eqref{eq:coarea},
$(1-s)f(s)\le\int_s^1 f(r)\dd r\le\beta V$. In particular,
\begin{equation}\label{eq:depths}
 p(t)\ge3P/4,\qquad f(1/2)\le2\beta P .
\end{equation}
The body $K_t$ contains a ball of radius $1-t>0$. Take its ellipsoid
$E$ from \eqref{eq:ell} with semiaxes $l_1\ge\cdots\ge l_n$ and set
$L_i=\prod_{j=1}^i l_j$, $L_0=1$. By perimeter monotonicity the
outer box of half-lengths $J_nl_i$ gives, with $M_n=2n(2J_n)^{n-1}$,
\begin{equation}\label{eq:upperaxes}
 \frac{3P}{4}\le p(t)
 \le 2(2J_n)^{n-1}\sum_{i=1}^n\prod_{j\ne i}l_j
 \le M_n L_{n-1}.
\end{equation}

To estimate $L_{n-2}$ let $W$ be the span of the first $n-2$ axis
directions and $Q$ the central section of $E$ parallel to $W$.
For $e$ in the set $\mathcal A=\{e\in\mathbb S^{n-1}:|\proj_W e|\le1/2\}$
the projection $\pi_e$ stretches every unit vector in $W$ by a
factor at least $\sqrt3/2$. Therefore
\[
 |\pi_e Q|_{n-2}\ge(\sqrt3/2)^{n-2}\omega_{n-2}L_{n-2},
\]
where $\omega_i$ is the volume of the $i$-dimensional unit ball
and $\omega_0=1$.

In $e^\perp$ the set $U_e=\pi_e K_{1/2}$ contains $\pi_e Q$ because
$t\ge1/2$. Add to $U_e$ a segment of length one centered at zero
and orthogonal to $\pi_e W$ in $e^\perp$. The sum lies in $\pi_e K$
by $K_{1/2}+\tfrac12 B\subset K$. Each nonempty interval fiber in
the direction of the segment gains length one. The projection of
$U_e$ onto $\pi_e W$ contains a translate of $\pi_e Q$, so Fubini's
theorem gives
\[
 |\pi_e K|_{n-1}-|U_e|_{n-1}\ge|\pi_e Q|_{n-2}.
\]
For $n=2$ the section $Q$ is a point and the gain is at least one.
Integrating in \eqref{eq:cauchy} yields
\[
 f(1/2)\ge k_nL_{n-2},\qquad
 k_n=q_n\sigma(\mathcal A)(\sqrt3/2)^{n-2}\omega_{n-2}>0 .
\]
By rotational invariance $k_n$ depends only on $n$.
Combining this with \eqref{eq:depths} and \eqref{eq:upperaxes} gives
\[
 l_{n-1}=\frac{L_{n-1}}{L_{n-2}}
 \ge\frac{3P}{4M_n}\frac{k_n}{2\beta P}
 =\frac{d_n}{\beta},\qquad d_n=\frac{3k_n}{8M_n}.
\]
The central section along the first $n-1$ axes supplies the disk.
\end{proof}

\begin{proof}[Proof of the estimate in Theorem~\ref{thm:eigen}]
The lower bound follows from Lemma~\ref{lem:normal}. Suppose
$\beta\le1/8$, set $t=1-4\beta$ and let $Q$ be the disk of radius $l\ge d_n/\beta$
given by Lemma~\ref{lem:disk}. Since $Q+tB\subset K$ and $K$ contains
an inball $x_0+B$, convexity gives, for $0<\theta<1$,
\[
 (1-\theta)x_0+\theta Q+\rho B\subset K,\qquad
 \rho=1-\theta(1-t).
\]
The set on the left contains a cylinder of radius $\theta l$ and
half-height $\rho$ perpendicular to the disk. Inscribe a cube of
half-side $\theta l/\sqrt{n-1}$ in its base. The product of the first
interval modes on the resulting open box gives
\begin{equation}\label{eq:box}
 \lambda\le \frac a{\rho^2}+\frac{a(n-1)^2}{(\theta l)^2}.
\end{equation}
The loss of half-height is $4\theta\beta$, while the contribution of
the base in \eqref{eq:box} is at most $a(n-1)^2\beta^2/(d_n^2\theta^2)$.
Balancing the two orders by taking $\theta=\beta^{1/3}$ gives
\[
 \rho=1-4\beta^{4/3}\ge3/4,\qquad \theta l\ge d_n\beta^{-2/3}.
\]
Since $\rho^{-2}-1\le4(1-\rho)$ on $[3/4,1]$, this proves
\[
 \lambda-a\le a\left(16+\frac{(n-1)^2}{d_n^2}\right)\beta^{4/3}.
\]
For $\beta>1/8$ the cube in the inball gives $\lambda\le an^2$ and
$16\beta^{4/3}>1$. Thus \eqref{eq:local-eig} holds with
\[
 H_n=a\max\left\{16+\frac{(n-1)^2}{d_n^2},\,16(n^2-1)\right\}.
\]
Scaling proves \eqref{eq:eigen}.
\end{proof}

\section{Sharpness on tapered strips}\label{sec:taper}

For the boxes in the proof of Corollary~\ref{cor:seq}, separation of
variables gives $\lambda-a=a(n-1)/L^2$. To produce a larger
correction while keeping $\beta$ of order $L^{-1}$, we decrease
the half-width linearly by $L^{-1}$ from the center to either end.
At distance $r$ from the center the transverse eigenvalue then
increases by order $r/L^2$. This matches the cost $r^{-2}$ of
localizing on a length $r$ when $r=L^{2/3}$.

\begin{proof}[Proof of sharpness in Theorem~\ref{thm:eigen}]
For $L\ge2$ set
\[
 S_L=\{(x,y)\in\R^2: |x|<L,\ |y|<1-|x|/L^2\},\qquad
 \Omega_L=S_L\times(-L,L)^{n-2},
\]
omitting the last factor if $n=2$. These domains are open, bounded
and convex. Put $s_L=\sqrt{1+L^{-4}}$. The distance between opposite
supporting planes among $\pm y\pm x/L^2=1$ is $2/s_L$. The origin
has distance $1/s_L$ from these planes and distance $L$ from the
coordinate cutoffs. Thus $R_L=1/s_L$. Integration and summation of
edge lengths give
\[
 |S_L|=4L-2,\qquad P(S_L)=4Ls_L+4(1-1/L).
\]
Perimeter-to-volume ratios add under Cartesian products, by summing
the product faces. Hence
\begin{equation}\label{eq:stripbeta}
 \beta_L=\frac{2+4(1-1/L)/s_L}{4L-2}
          +\frac{n-2}{Ls_L}\sim\frac{n-1/2}{L}.
\end{equation}

The transverse eigenvalue increases at least linearly in $|x|$.
Indeed, for $|x|<L$,
\[
 \frac{a}{(1-|x|/L^2)^2}\ge a+2aL^{-2}|x|.
\]
Extending $v\in C_c^\infty(\Omega_L)$ by zero and applying the
Dirichlet inequality in $y$ while retaining the $x$-derivative gives
\begin{equation}\label{eq:potential}
 \int_{\R^n}|\nabla v|^2-a\int_{\R^n}v^2
 \ge\int_{\R^n}\big(|\partial_x v|^2+2aL^{-2}|x|v^2\big).
\end{equation}
For $g\in C_c^\infty(\R)$ with $\|g\|_2=1$ one has
\[
 \int_\R\big(|g'|^2+2a|s|g^2\big)\dd s\ge1/64 .
\]
If at least half of the mass lies outside $[-1,1]$, the potential
contributes at least $a$. Otherwise, integrating $(g^2)'$ and using
Cauchy--Schwarz gives $1/2\le2\|g\|_\infty^2\le4\|g'\|_2$.

On each line parallel to the $x$-axis put $x=L^{2/3}s$. Relative
to the squared norm, both terms on the right of \eqref{eq:potential}
acquire the factor $L^{-4/3}$. Integrating the one-dimensional
inequality over the remaining coordinates and using \eqref{eq:var}
yields
\[
 \lambda_1(\Omega_L)\ge a+\frac{L^{-4/3}}{64},\qquad
 \lambda_1(\Omega_L)R_L^2-a
 \ge\frac{L^{-4/3}/64-aL^{-4}}{1+L^{-4}} .
\]
Since $L^{-4}=o(L^{-4/3})$, \eqref{eq:stripbeta} gives the claimed
lower bound $c'_n\beta_L^{4/3}$ for all sufficiently large $L$.
\end{proof}

The same domains establish sharpness in \eqref{eq:saracco}. Writing
$X_L=2R_L\sqrt{\lambda_1(\Omega_L)}/\pi\le n$, we obtain
\[
 X_L-1=\frac{\lambda_1(\Omega_L)R_L^2-a}{a(X_L+1)}
 \ge\frac{c'_n}{a(n+1)}\beta_L^{4/3}.
\]
On the other hand, Lemma~\ref{lem:normal} and scaling give, for
every $\gamma>4/3$,
\[
 0\le\big(R_Lh(\Omega_L)-1\big)^\gamma
 \le\beta_L^\gamma=o(\beta_L^{4/3}).
\]
Consequently no estimate of the form \eqref{eq:saracco} with a
larger power can hold uniformly in this class.

\appendix
\section{Strictness on bounded convex domains}\label{app:strict}

We prove Proposition~\ref{prop:strict} following the level-set argument
of Zhang and Zhou~\cite[Theorem~1.1]{ZZ}. The point at which the
dimension enters is a strict inequality for the tangential Hessian on
an interior level surface.

\subsection{Concavity and regular levels}

Let $G\subset\R^k$ be as in Proposition~\ref{prop:strict} and let $u$
be its torsion function. It is smooth in $G$ and positive by comparison
with the solutions $(r^2-|x-p|^2)/(2k)$ on interior balls of center
$p$ and radius $r$. It extends continuously by zero to $\partial G$.
Indeed, at each boundary point take the inward coordinate $s$ from a
supporting hyperplane. For $b>\diam G$ the function $s(b-s)/2$
is an upper barrier by weak comparison.

We recall a proof of the concavity of $w=\sqrt u$, a special case of
the power concavity theorem of Kennington~\cite{Kennington}.
First assume each boundary point admits an interior tangent ball.
Suppose that the function on $\overline G\times\overline G$ given by
\[
 \frac{w(x)+w(y)}{2}-w\left(\frac{x+y}{2}\right)
\]
has a positive maximum at $(x,y)$. Write $z=(x+y)/2$ and
$b_0=(w(x)+w(y))/2$. At least one endpoint, and hence $z$, lies
in $G$. If the other endpoint were on the boundary, moving it a
distance $\epsilon$ toward the center of a tangent ball of radius $r$
would increase its value of $w$ by at least
$\sqrt{(2r\epsilon-\epsilon^2)/(2k)}$. The value at the midpoint
would change by $O(\epsilon)$, contradicting maximality. Thus both
endpoints are interior.

Stationarity gives the same gradient $p$ of $w$ at $x,y,z$.
Summing the second derivatives of the displayed function in the
directions $(w(x)e_i,w(y)e_i)$ and using
$w\Delta w=-1/2-|\nabla w|^2$, we obtain
\begin{align*}
 0&\ge \tfrac12\big(w(x)^2\Delta w(x)+w(y)^2\Delta w(y)\big)
          -b_0^2\Delta w(z)\\
  &=\big(\tfrac12+|p|^2\big)\left(\frac{b_0^2}{w(z)}-b_0\right)>0 .
\end{align*}
This contradiction proves midpoint concavity, hence concavity by
continuity. In general translate $G$ so that $rB\subset G$ for some
$r>0$. The domains $\interior(\overline G+\epsilon B)$ have interior
tangent balls of radius $\epsilon$ by nearest-point projection and
are contained in $bG$ for $b=1+\epsilon/r$. Comparison bounds their
torsion functions on $G$ between $u(x)$ and $b^2u(x/b)$. Passing
to the limit proves concavity of $\sqrt u$ on $G$.

Put $M=\max u$. By concavity of $w$ every critical point of $u$ in
$G$ is a maximum. The maximum set is convex and has empty interior
by $-\Delta u=1$, hence is null. For $0<t<M$ the set $G_t=\{u>t\}$
has smooth boundary compactly contained in $G$. Define
\[
 V_0=|G|,\qquad v(t)=\frac{|G_t|}{V_0},\qquad
 S(t)=\int_{G_t}(u-t)\dd x=V_0\int_t^M v(s)\dd s .
\]
Coarea on compact regular bands exhausting $\{0<u<M\}$ shows that
the distribution of $u$ under $\mathrm dx/V_0$ has density $-v'$.
Indeed, there is no mass at either endpoint. Thus $v$ is absolutely
continuous on $[0,M]$ with $v(0)=1$, $v(M)=0$. Coarea and integration
of the equation give
\begin{equation}\label{eq:flux}
 -V_0v'(t)=\int_{\partial G_t}\frac{\dd S_x}{|\nabla u|}>0,\qquad
 V_0v(t)=\int_{\partial G_t}|\nabla u|\dd S_x
\end{equation}
for almost every $t\in(0,M)$, with the second identity valid at
every such level.

\subsection{A strict inequality for superlevel sets}

Fix $0<t<M$ and set $Z=|\nabla u|^2+2(u-t)$. At a regular point
put $\xi=\nabla u/|\nabla u|$. Since $u=w^2$ and $w$ is concave,
$D^2u$ is nonpositive on $\xi^\perp$. Therefore
\begin{equation}\label{eq:sign}
 \nabla Z\cdot\nabla u
 =2|\nabla u|^2(u_{\xi\xi}+1)
 =-2|\nabla u|^2\tr_{\xi^\perp} D^2u\ge0.
\end{equation}
The left side vanishes at critical points.

We show that \eqref{eq:sign} is strict somewhere in $G_t$.
Choose $t<s<M$, a point $p\in G_s$ and a farthest point
$q\in\overline{G_s}$ from $p$. The enclosing ball of radius
$b=|q-p|$ is tangent to $\partial G_s$ at $q$, so
$q-p=-b\xi(q)$. For a smooth curve $\gamma$ in $\partial G_s$ with
$\gamma(0)=q$ and unit tangent $\gamma'(0)=\tau$, differentiating
$|\gamma-p|^2$ twice at its maximum gives
$\xi(q)\cdot\gamma''(0)\ge1/b$. Differentiating $u(\gamma)=s$
then gives
\[
 u_{\tau\tau}(q)=-\nabla u(q)\cdot\gamma''(0)
 \le-|\nabla u(q)|/b .
\]
There is at least one tangential direction since $k\ge2$. Hence
$\nabla Z\cdot\nabla u$ is strictly positive in a neighborhood of
$q$ in $G_t$.

Testing the equation on $G_t$ with $u-t$ yields
$\int_{G_t}|\nabla u|^2=S(t)$. Integration by parts therefore gives
\begin{align*}
 3S(t)&=\int_{G_t} Z(-\Delta u)\dd x\\
      &=\int_{\partial G_t}|\nabla u|^3\dd S_x
          +\int_{G_t}\nabla Z\cdot\nabla u\dd x
       >\int_{\partial G_t}|\nabla u|^3\dd S_x .
\end{align*}
Applying Cauchy--Schwarz to
$|\nabla u|=|\nabla u|^{3/2}|\nabla u|^{-1/2}$ on $\partial G_t$
and using \eqref{eq:flux} yields, almost everywhere,
\[
 V_0^2v^2
 \le\left(\int_{\partial G_t}|\nabla u|^3\dd S_x\right)
     \left(\int_{\partial G_t}\frac{\dd S_x}{|\nabla u|}\right)
 <-3SV_0v'.
\]
On each interval $[0,t]$ with $t<M$ the function $v$ is bounded
away from zero. Thus $S/v^3$ is absolutely continuous there and
\[
 \left(\frac{S}{v^3}\right)'=\frac{-V_0v^2-3Sv'}{v^4}>0
 \quad\text{almost everywhere}.
\]
Since $S(0)=T(G)$, integration gives
\begin{equation}\label{eq:strictS}
 S(t)>T(G)v(t)^3\qquad(0<t<M).
\end{equation}

\subsection{The Rayleigh quotient}

Set $c=\pi/2$ and define
\[
 \psi(y)=\frac{\sin(cy)}{y}\quad(0<y\le1),\qquad
 \psi(0)=c,\qquad \phi(t)=\int_0^t\psi(v(s))\dd s .
\]
The function $g=(\phi')^2$ is absolutely continuous, $g(0)=1$ and
$g'>0$ almost everywhere. Indeed, $v'<0$ almost everywhere and
$\psi'<0$ on $(0,1]$ since $(\sin z-z\cos z)'=z\sin z$.
The Lipschitz chain rule gives $\phi(u)\in H^1_0(G)$.
Coarea, \eqref{eq:flux}, integration by parts and \eqref{eq:strictS}
give
\begin{align*}
 \mathcal E:=\int_G|\nabla\phi(u)|^2\dd x
 &=V_0\int_0^M vg\dd t
   =T(G)+\int_0^M Sg'\dd t\\
 &>T(G)\left(1+\int_0^M v^3g'\dd t\right)\\
 &=3T(G)\int_0^M(-v')\sin^2(cv)\dd t
   =\frac{3T(G)}{2}.
\end{align*}
Here $[v^3g]_0^M=-1$, $v^2g=\sin^2(cv)$, and the final substitution
is $y=v(t)$. On the other hand, $vg=\sin(cv)\phi'$. Integrating by
parts with $\phi(0)=v(M)=0$ yields
\[
 \mathcal E=cV_0\int_0^M\phi\cos(cv)(-v')\dd t .
\]
Since $\int_0^M\cos^2(cv)(-v')\dd t=1/2$ and
$V_0\int_0^M\phi^2(-v')\dd t=\int_G\phi(u)^2\dd x$,
Cauchy--Schwarz gives
\[
 \mathcal E^2\le\frac{aV_0}{2}\int_G\phi(u)^2\dd x .
\]
Consequently
\[
 \lambda_1(G)\le\frac{\mathcal E}{\int_G\phi(u)^2\dd x}
 \le\frac{aV_0}{2\mathcal E}<\frac{aV_0}{3T(G)} .
\]
This proves Proposition~\ref{prop:strict}.\hfill$\square$

\bibliographystyle{plain}
\bibliography{refs}

@misc{ADGS,
  author = {Amato, Vincenzo and Della Pietra, Francesco and Gavitone, Nunzia and Sannipoli, Rossano},
  title = {Quantitative inequalities for the mean-to-max ratio of the torsion function and for the {P\'olya} functional},
  year = {2026},
  howpublished = {\href{https://arxiv.org/abs/2612.39408}{arXiv:2612.39408}}
}

@article{AGS,
  author = {Amato, Vincenzo and Gavitone, Nunzia and Sannipoli, Rossano},
  title = {On the optimal sets in {P\'olya} and {Makai} type inequalities},
  journal = {ESAIM Control Optim. Calc. Var.},
  volume = {32},
  year = {2026},
  doi = {10.1051/cocv/2026038},
  note = {\href{https://doi.org/10.1051/cocv/2026038}{Paper No.~55}. Preprint \href{https://arxiv.org/abs/2410.06858}{arXiv:2410.06858}}
}

@article{vdBBP,
  author = {van den Berg, M. and Buttazzo, G. and Pratelli, A.},
  title = {On relations between principal eigenvalue and torsional rigidity},
  journal = {Commun. Contemp. Math.},
  volume = {23},
  number = {8},
  year = {2021},
  doi = {10.1142/S0219199720500935},
  note = {\href{https://doi.org/10.1142/S0219199720500935}{Paper No.~2050093}. Preprint \href{https://arxiv.org/abs/1910.14593}{arXiv:1910.14593}}
}

@article{vdBFNT,
  author = {van den Berg, M. and Ferone, V. and Nitsch, C. and Trombetti, C.},
  title = {On {P\'olya's} inequality for torsional rigidity and first {Dirichlet} eigenvalue},
  journal = {Integral Equations Operator Theory},
  volume = {86},
  year = {2016},
  pages = {579--600},
  doi = {10.1007/s00020-016-2334-x},
  note = {\href{https://arxiv.org/abs/1602.04618}{arXiv:1602.04618}}
}

@misc{Colbrook,
  author = {Colbrook, Matthew J.},
  title = {The sharp upper constant for the eigenvalue--torsion product on convex domains},
  howpublished = {\href{https://github.com/MColbrook/AIM/blob/b2ec0fac559f532fc0ed04fce81deea0ce07c68b/research/solutions/1028-eigenvalue-torsion-upper-constant/aim1028.tex}{AIM problem 1028, manuscript}},
  year = {2026}
}

@article{Kennington,
  author = {Kennington, A. U.},
  title = {Power concavity and boundary value problems},
  journal = {Indiana Univ. Math. J.},
  volume = {34},
  year = {1985},
  pages = {687--704}
}

@misc{Saracco,
  author = {Saracco, Giorgio},
  title = {A complete characterization of maximizing sequences for reverse {Cheeger}-type inequalities},
  year = {2026},
  howpublished = {\href{https://arxiv.org/abs/2612.26272}{arXiv:2612.26272}}
}

@misc{ZZ,
  author = {Zhang, Wei and Zhou, Qi},
  title = {Sharp bounds for the {P\'olya} functional on convex domains},
  year = {2026},
  howpublished = {\href{https://arxiv.org/abs/2612.37164}{arXiv:2612.37164}}
}
\end{document}